\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=.96in,vmargin=.9in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{xcolor}
\definecolor{ink}{RGB}{18,67,103}
\definecolor{teal}{RGB}{17,116,110}
\definecolor{rust}{RGB}{162,66,27}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[hidelinks,unicode]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}{Corollary}
\newcommand{\Q}{\mathbb Q}
\newcommand{\FF}{\mathbb F}
\newcommand{\spec}{\Pi_u^{(3)}}
\newcommand{\rev}{\operatorname{rev}}
\newcommand{\sym}{\operatorname{sym}}
\newcommand{\nm}{\nrightarrow}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\dotsite}[2]{\fill[ink] (#1) circle (1.85pt) node[below=2pt] {$#2$};}
\hypersetup{pdftitle={Prescribing the algebraic degree of the uniform Tur\'an density of a single 3-graph},pdfauthor={Matthew Teschke}}
\title{Prescribing the algebraic degree of the uniform\\
Tur\'an density of a single 3-graph}
\author{Matthew Teschke}
\date{December 2026}

\begin{document}
\maketitle
\begin{abstract}
For every integer $d\ge2$ we construct a strictly increasing sequence
of uniform Tur\'an densities converging to $1/2$. Each term has degree
exactly $d$ over $\Q$ and is realized by a single $3$-graph. We choose
palettes whose optimizing weight has degree $d$ and recover that
weight as the unique multiple root of a polynomial over the field
generated by the density.

A graph with $17$ vertices and $107$ edges has uniform density
$(35+13\sqrt{13})/486$. Deleting $26$ specified edges leaves an
$81$-edge graph that is inclusion-minimal for this density. A four-color
palette gives a cubic density, and we classify all degree drops in
its one-parameter family. An inner-product rule in eight dimensions
realizes a scaled sequence of Liu and Pikhurko by single $3$-graphs
with $O((2^h)^8)$ vertices for degree $2^h$.
\end{abstract}

\section{Introduction}

How much control do we have over the algebraic degree of a uniform
Tur\'an density when we forbid just one $3$-graph? We can prescribe
the degree and still have infinitely many choices of density near
a common limit.

A $3$-graph is a finite set of vertices together with a collection of
three-element edges. A copy need not be induced. Write $e_H(U)$ for
the number of edges of $H$ contained in $U$. The \emph{uniform Tur\'an
density} $\pi_u(F)$ is the supremum of those $\delta\in[0,1]$ for which,
for every $\mu>0$, there are arbitrarily large $F$-free $3$-graphs $H$
on $n$ vertices satisfying
\[
 e_H(U)\ \ge\ \delta\binom{|U|}{3}-\mu n^3
 \qquad\text{for every }U\subseteq V(H).
\]
Thus a dense part of the host cannot compensate for a sparse part of
linear size. For background see Reiher's survey~\cite{Reiher} of this
problem of Erd\H{o}s and S\'os. Write $\spec$ for the set of values
$\pi_u(F)$ as $F$ ranges over single $3$-graphs with at least one
edge. All algebraic degrees are over~$\Q$.

\begin{theorem}\label{thm:A}
For every integer $d\ge2$ there is a strictly increasing sequence
$(\lambda_i)$ in $\spec$ with $\lambda_i\to 1/2$ and
$[\Q(\lambda_i):\Q]=d$ for every $i$.
\end{theorem}

Our opening example fits in one table. Its two pair colorings use
orders that differ only in the position of vertex~$6$.

\begin{theorem}\label{thm:B}
The $3$-graph $F_{17}$ in Table~\ref{tab:graph} has $17$ vertices,
$107$ edges and
\[
 \pi_u(F_{17})=\frac{35+13\sqrt{13}}{486}\in\Q(\sqrt{13})\setminus\Q .
\]
\end{theorem}

For a $P_2$-coloring, order the vertices and color the pairs with
$0,1,2$ so that $\chi(ij)<\chi(ik)$ and $\chi(jk)=0$ on every edge
$i<j<k$. No order of $F_{17}$ permits such a coloring.

\begin{corollary}\label{cor:minimal}
Let $F^-$ be obtained from $F_{17}$ by deleting the following triples,
where \textup{\texttt{A}} through \textup{\texttt{H}} denote $10$ through $17$.
\begin{center}\normalfont\ttfamily
139 169 189 18G 19B 1GH 28A 29F 29G 2AF 2BC 2DH 2EH\\
35C 469 4CH 567 569 56E 58G 59F 6AH 7AF 8CF 8CH BDG
\end{center}
For every $H\subseteq F_{17}$ with $m\ge1$ edges,
$\pi_u(H)=\pi_u(F_{17})$ if and only if $H$ has no $P_2$-coloring.
If $H$ is $P_2$-colorable and $m\le80$, then
\[
 \pi_u(H)\le\max_{0\le y\le1}y(1-y)(1-241y/320)
 <0.168184667<\pi_u(F_{17}).
\]
The $17$-vertex, $81$-edge graph $F^-$ is inclusion-minimal both
for failure of $P_2$-colorability and for its uniform Tur\'an density.
All graphs $F^-\subseteq H\subseteq F_{17}$ have density $\pi_u(F_{17})$,
giving $2^{26}$ labeled graphs and at least $27$ isomorphism classes.
\end{corollary}

\paragraph{Why one forbidden graph matters.}
A palette is a rule for deciding which triples to keep after coloring
the pairs of an ordered vertex set. The best choice of color
probabilities can be irrational. King, Sales and Sch\"ulke~\cite{KSS}
realized scaled Lagrangians by forbidding families. King, Piga, Sales
and Sch\"ulke~\cite[Theorem~1.1]{KPSS} showed that every palette
maximum is the uniform density of a finite forbidden family. This
includes irrational values. Li and Liu~\cite{LL} study the spectrum
as the forbidden family varies under more general uniformity conditions.

The difficulty is that different palettes of density above the
proposed value may admit different members of the family. We need
one graph that all such palettes admit. Even two forbidden graphs can
have joint uniform density strictly smaller than either individual
density~\cite[Theorem~1.8]{LSWZ}. For single graphs, Lin, Wang, Zhou
and Zhou~\cite[Theorems~1.9 and~1.10]{LWZZ} realize
$((r-2)/(r-1))^2$ for $r\ge3$. Lamaison~\cite[Theorem~1.2]{Lam}
realized the rational sequence $(r-1)/(2r)$, $r\ge2$, accumulating
at $1/2$. Lin, Sun, Wang and Zhou~\cite[Theorem~1.7]{LSWZ} include
these values in a list valid in all uniformities.

Kr\'al', Ku\v{c}er\'ak, Lamaison and Tardos (KKLT)
\cite[Theorem~22]{KKLT} report a theorem of Lamaison and Wu
that for every $k$ a single $3$-graph has uniform density of degree
at least $k$. They indicate how to combine their criterion
\cite[Theorem~16]{KKLT} with Liu and Pikhurko's result on ordinary
Tur\'an densities of finite families~\cite{LP}. KKLT list the work
of Lamaison and Wu as in preparation. We take unbounded degree as
announced. Theorem~\ref{thm:A} prescribes the exact degree at every
term of an increasing sequence converging to $1/2$.

For $k\ge3$ and $1\le\ell<k$, Xiao and Yang~\cite[Theorem~1.1]{XY}
prescribe any number field $K\subseteq\mathbb R$ as the field
generated by the minimum $\ell$-degree Tur\'an density of a single
$k$-graph. Their densities approach $1$ from below. Minimum degree
counts extensions of each $\ell$-set in the whole host. For example, deleting all triples
inside a small fixed fraction of the vertices of a complete $3$-graph
leaves high minimum vertex and pair degrees but a linear-sized
independent set. Thus the uniform question is distinct.

\paragraph{How the degree is controlled.}
We group the colors into a low part of size $q$ and high blocks of
sizes $n_1,\ldots,n_m$. The block sizes control the degree of a
polynomial equation for the total high mass. The parameter $q$
appears linearly, so integral Hilbert irreducibility applies. The
delicate point is that even a high-degree optimizer could give a
rational value. We recover the optimizer by counting the intersections
of a rational function with a horizontal line. For the smallest
cubic family one can dispense with specialization entirely.

\newpage
\begin{theorem}\label{thm:C}
The maximum of the four-color palette $P(1;2,1)$ is the unique
positive root of
\[
 4X^3+152X^2+288X-117=0.
\]
For every integer $q\ge1$ the maximum of $P(q;2,1)$ belongs to
$\spec$. Its degree is three except at $q=8$ and $q=63$, when it
is two.
\end{theorem}

Sections~\ref{sec:kklt}--\ref{sec:cubic} use KKLT to realize the block
palettes by single graphs. Our last construction gives the edges
directly. Every vertex order must contain a certain binary tree of triples.

\begin{theorem}\label{thm:D}
Put $a_0=0$ and $a_h=2/\sqrt{27(1-a_{h-1})}$ for $h\ge1$.
For each such $h$ let $k=2^{h+1}+1$ and let $p$ be the least prime
greater than $8k$. The inner-product rule of Section~\ref{sec:field}
gives a single $3$-graph on $\FF_p^8$ with uniform density $a_h$
of degree $2^h$. Its order is $M=p^8=O((2^h)^8)$.

At heights one and two the same rule gives smaller graphs $F_1$ on
$\FF_7^{12}$ and $F_2$ on $\FF_{17}^{11}$ with
\[
 \pi_u(F_1)=\frac{2\sqrt3}{9},\qquad
 \pi_u(F_2)=\frac{2}{\sqrt{27(1-2\sqrt3/9)}} .
\]
The second value satisfies $621X^4-216X^2+16=0$.
\end{theorem}

The numbers $\mu_h=3a_h/2$ are exactly the sequence of Liu and
Pikhurko~\cite[Proposition~3.1 and Lemma~3.2(e)]{LP}. The contribution
of Theorem~\ref{thm:D} is the realization of $2\mu_h/3$ as the uniform
density of one explicitly specified $3$-graph of polynomial order
in the degree. Section~\ref{sec:tower} gives an alternative $3$-adic
proof of the degree. The two smaller examples and Theorem~\ref{thm:B}
have Lean proofs conditional on Lamaison's palette theorem
(Section~\ref{sec:verify}). Appendix~\ref{sec:small} gives lower bounds
of $14$ and $33$ vertices under the respective tree palette conditions.

\section{From palette obstructions to a density}\label{sec:pal}

We separate two tasks. A rule that fails to color $F$ gives a lower
bound. For the upper bound we find small configurations of words
whose presence would let us color $F$. Avoiding those configurations
will force the entire palette to obey the lower-bound rule, after a
change of color names.

A \emph{palette} $P$ consists of a finite nonempty set $C$ of colors
and a set $W(P)\subseteq C^3$ of words. We write $(a,b,c)\in P$ for
membership in $W(P)$. A $P$-coloring is a linear order on the vertices
and a function $\chi$ on unordered pairs with values in $C$ such that
for every edge $i<j<k$,
\[
             (\chi(ij),\chi(ik),\chi(jk))\in P .
\]
Throughout, positions are $(12,13,23)$ as in KKLT~\cite{KKLT}.
The deletion order of~\cite[Definition~1.2]{LSWZ} is $(23,13,12)$,
so one reverses each word to translate between conventions.
The palette $\rev P$ has words $(c,b,a)$ for $(a,b,c)\in P$.
Reversing the vertex order converts a $P$-coloring into a
$\rev P$-coloring with the same pair colors.

For a probability vector $p$ on $C$ let
\[
 w(P,p)=\sum_{(a,b,c)\in P}p_a p_b p_c,\qquad
 \lambda(P)=\max_p w(P,p),\qquad
 d(P)=\frac{|W(P)|}{|C|^3}.
\]
The maximum, called the Lagrangian, exists by compactness. The last
quantity uses uniform weights. A homomorphism $T\to P$ is a map of
colors sending words to words. It can identify colors. It carries
colorings forward, and pushing a probability vector forward can only
increase the word probability. Indeed, every successful draw of three
independent colors remains successful.

\paragraph{The external density theorem.}
Lamaison~\cite[Theorem~1.1]{Lam} proves
\begin{equation}\label{eq:lam}
 \pi_u(F)=\sup\{d(T): F\text{ has no }T\text{-coloring}\}.
\end{equation}
If $F$ has no $P$-coloring then $\pi_u(F)\ge\lambda(P)$. To see this,
first take rational weights $p_i=k_i/K$ with $\sum k_i=K$. Replace
color $i$ by $k_i$ copies, allowing every lift of every word, including
independent choices at repeated positions. Projection rules out a
coloring and the unweighted density is $w(P,p)$. Approximate an
optimizer by rational probability vectors and use continuity.

\begin{lemma}[Two orientations]\label{lem:two}
Suppose a finite list $\mathcal A$ of palettes satisfies, for every $T$,
\begin{equation}\label{eq:dual}
 T\to P\quad\Longleftrightarrow\quad
 \bigl(\text{for every }A\in\mathcal A,\ A\nm T\bigr).
\end{equation}
For $A,B\in\mathcal A$ let $Q_{AB}=A\sqcup\rev B$, with disjoint
color sets and no mixed words. If $F$ has no $P$-coloring but has
a $Q_{AB}$-coloring for each ordered pair, then $\pi_u(F)=\lambda(P)$.
\end{lemma}

\begin{proof}
Let $T$ fail to color $F$. If both $T$ and $\rev T$ fail to map to
$P$, choose $A\to T$ and $B\to\rev T$ by~\eqref{eq:dual}. Together
they map $Q_{AB}$ to $T$, giving the forbidden coloring. Thus one
orientation maps to $P$. Since $d(T)=d(\rev T)$, pushing forward the
uniform weights gives $d(T)\le\lambda(P)$. Apply~\eqref{eq:lam} and
the cloning argument.
\end{proof}

\section{A graph on seventeen vertices}\label{sec:17}

The small example comes from a rule that compares the first two
colors and fixes the third. We first solve the optimization problem
for the whole family. Then we give the two colorings that certify
the upper bound and a finite proof that every proposed order fails
for the lower palette.

\subsection{A comparison and a fixed last color}

Fix an integer $r\ge2$. Use colors $0,\ldots,r$ and put
\[
               P_r=\{(i,j,0):0\le i<j\le r\}.
\]
In any palette $T$, draw an arc from $a$ to $b$ for each $(a,b,c)\in T$.
The \emph{middle support} consists of the heads of arcs.
Consider the following palettes, taking all differently named colors
to be distinct before applying a homomorphism.
\[
 \begin{aligned}
 G_1&=\{(x,u,y),(v,w,u)\},\\
 G_2&=\{(x_i,x_{i+1},y_i):0\le i\le r\}.
 \end{aligned}
\]
The first tests overlap between middle and last positions. The second
tests a walk of length $r$ within the middle support, with an initial
arc witnessing membership of its starting point. Thus for $r=2$ the
two-step test uses \emph{three} words. Walks may repeat vertices or
arcs.

\begin{lemma}[Walk ranks]\label{lem:walk}
The list $G_1,G_2$ satisfies~\eqref{eq:dual} for $P_r$.
Each test is minimal under deletion of words.
\end{lemma}

\begin{proof}
Neither test maps into $P_r$. Every middle color there is positive,
every last color is zero and every arc increases. Conversely, in the
absence of the tests give each color the length of a longest walk
ending there, allowing length zero. These ranks are at most $r$ and
strictly increase on arcs by extension. Every last color has rank
zero by exclusion of $G_1$. This is the desired homomorphism. Removing
a word from $G_1$ leaves just one word. Removing one from $G_2$ leaves
paths of length at most $r$ with free last colors. Both remainders
map to $P_r$.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,draw=ink,text=ink,font=\small,
  arr/.style={-{Stealth[length=4pt]},line width=.75pt,shorten >=2pt,shorten <=2pt},
  ball/.style={circle,draw=ink,fill=ink!6,minimum size=17pt,inner sep=0pt}]
\node at (1.8,1.68) {$P_2$};
\foreach \i in {0,1,2} \node[ball] (v\i) at (.32+1.48*\i,.48) {$\i$};
\draw[arr] (v0)--(v1);
\draw[arr] (v1)--(v2);
\draw[arr] (v0) to[bend left=32] (v2);
\node at (1.8,-.22) {$010,\ 020,\ 120$};
\draw[ink!30] (4.1,-.48)--(4.1,1.9);
\node at (6.5,1.68) {$G_1$ \enspace overlap};
\node at (6.5,.94) {$(x,\ {\color{rust}\boldsymbol u},\ y)$};
\node at (6.5,.29) {$(v,\ w,\ {\color{rust}\boldsymbol u})$};
\draw[ink!30] (8.8,-.48)--(8.8,1.9);
\node at (11.88,1.68) {$G_2$ \enspace walk on middle colors};
\fill[teal!9,rounded corners=3pt] (10.64,.11) rectangle (14.62,1.03);
\foreach \i in {0,...,3} \node (p\i) at (9.73+1.43*\i,.57) {$x_{\i}$};
\foreach \i/\j in {0/1,1/2,2/3} \draw[arr] (p\i)--(p\j);
\node[teal,font=\footnotesize] at (12.63,-.23) {middle support};
\draw[ink!30] (-.22,-.69)--(14.92,-.69);
\begin{scope}[shift={(.78,-2.34)}]
\draw[ink!55] (0,0)--(4.95,0);
\draw[thick] (0,0) to[bend left=32] (4.95,0);
\draw[thick,rust] (1.65,0) to[bend left=23] (4.95,0);
\foreach \i/\v in {0/a,1/i,2/b,3/j} {\dotsite{1.65*\i,0}{\v}}
\node at (2.47,-.92) {$aij,\ ibj$\quad $\chi(ij)=0$ and $\chi(ij)>0$};
\end{scope}
\begin{scope}[shift={(8.44,-2.34)}]
\draw[ink!55] (0,0)--(5.6,0);
\foreach \i/\angleval in {2/17,3/24,4/31} \draw[thick] (0,0) to[bend left=\angleval] (1.4*\i,0);
\foreach \i/\v in {0/i,1/j,2/k,3/t,4/u} {\dotsite{1.4*\i,0}{\v}}
\node at (2.8,-.92) {$ijk,\ ikt,\ itu$\quad four increasing colors};
\end{scope}
\end{tikzpicture}
\caption{Above, an arc records the first two positions of a word.
The last color in $P_2$ is always zero. Below, vertices are read from
left to right. Each arc spans the extreme pair of the indicated edge.
The shared pair on the left and the successive pairs at $i$ on the
right give the two obstructions.}\label{fig:walk}
\end{figure}

\begin{lemma}[The three-factor maximum]\label{lem:quad}
With $D_r=3r^2+1$,
\[
 \lambda(P_r)=\frac{9r^2-1+D_r\sqrt{D_r}}{27r(r+1)^2}.
\]
\end{lemma}

\begin{proof}
Let $y$ be the total mass of positive colors. The words starting
with zero contribute $(1-y)^2y$. The other words contribute
\[
 \frac{1-y}{2}\left(y^2-\sum_{i=1}^r p_i^2\right)
 \le \frac{1-y}{2}\left(1-\frac1r\right)y^2 ,
\]
with equality at $p_i=y/r$ for $i>0$. Adding gives
$g_r(y)=y(1-y)(1-cy)$, where $c=(r+1)/(2r)$.
The derivative $1-2(1+c)y+3cy^2$ is positive at $0$ and negative
at $1$ since $r\ge2$. Its smaller root
$y_*=(3r+1-\sqrt{D_r})/(3(r+1))$ is the unique maximum point
on $[0,1]$. Substitution in $3g_r(y_*)=2y_*-(1+c)y_*^2$ gives the formula.
\end{proof}

\subsection{Two colorings and an exclusion of all orders}

From now until the end of the section take $r=2$ and abbreviate
$Q_{G_iG_j}$ to $Q_{ij}$. Table~\ref{tab:graph} defines $F_{17}$
and specifies two functions on its pairs. The rows for the pair
colors always use the numerical order of the labels, even when
the order used to read the words changes.

\begin{table}[htbp]
\centering
\caption{The graph $F_{17}$ and its pair colors. Letters
\texttt{A} through \texttt{H} stand for $10$ through $17$.
Each entry $jk$ in row $i$ of the upper panel gives the edge $ijk$.
For example, \texttt{6 AG} gives $\{6,10,16\}$. In the lower panel
each string lists colors on $ij$ for $j=i+1,\ldots,17$, in order.
Rows with no entries are omitted.}\label{tab:graph}
\smallskip
{\small\ttfamily
\begin{tabular}{@{}r@{\qquad}l@{}}
\toprule
$i$&\normalfont Completing pairs $jk$\\
\midrule
1 & 37 39 3E 4B 5B 67 69 6E 7H 89 8A 8G 9B 9F AB AD AF CD CF CH EF EH GH\\
2 & 39 3E 45 4D 5C 6C 6F 7D 7E 89 8A 9C 9F 9G AF BC BF DF DH EF EG EH\\
3 & 45 4D 5B 5C 6B 6C 8A 8G AB DH FH GH\\
4 & 68 69 6E 7E 9G AE CH EG EH FG FH\\
5 & 67 69 6E 7H 89 8A 8G 9F AF DE DG EF EH GH\\
6 & AG AH\\
7 & 89 8A 8G 9C 9F AF BC BF\\
8 & BF CF CH DF DH EF EH\\
9 & AE DH EH\\
A & CG\\
B & DE DG EH GH\\
\bottomrule
\end{tabular}

\smallskip
\begin{tabular}{@{}rll@{\qquad\quad}rll@{}}
\toprule
$i$ & $\chi_A$ & $\chi_B$ & $i$ & $\chi_A$ & $\chi_B$\\
\midrule
1 & 0688686889898989 & 0344543445454545 & 9 & 65588559 & 31144115\\
2 & 668866888988999 & 334633444544555 & A & 5257533 & 1312146\\
3 & 68876789987889 & 34623245542445 & B & 568589 & 134145\\
4 & 7668865878899 & 2534431424455 & C & 50515 & 10121\\
5 & 686885568989 & 543441134545 & D & 7575 & 2121\\
6 & 77705507544 & 11150001010 & E & 555 & 111\\
7 & 6888977985 & 3444522541 & F & 55 & 11\\
8 & 778888979 & 224444525 & G & 5 & 1\\
\bottomrule
\end{tabular}}
\end{table}

\begin{lemma}[Upper colorings]\label{lem:color}
The graph $F_{17}$ admits all four $Q_{ij}$.
\end{lemma}
\begin{proof}
Read each edge in numerical order for $\chi_A$ and move $6$
immediately before $17$ for $\chi_B$. Counting words gives
\[
 \begin{array}{c|rrrr}
 \chi_A&231&043&687&895\\ \hline
 \text{count}&1&2&40&64
 \end{array}
 \qquad
 \begin{array}{c|rrr}
 \chi_B&342&451&560\\ \hline
 \text{count}&32&70&5
 \end{array}
\]
The first two words of $\chi_A$ form $G_1$, the other two $\rev G_1$. The three edges in the first summand are
$\{6,10,16\}$, $\{6,10,17\}$ and $\{10,12,16\}$.
In the second order these edges form a path through $12,16,6,17$
in the link of $10$. Along the path $\chi_B$ gives $342,451,560$
in succession. These are all its words, forming a copy of $G_2$.
Thus $\chi_B$ works in the first summand of both $Q_{21}$ and
$Q_{22}$. Reversing its order gives the second summand of $Q_{12}$.
For example, $\{6,10,16\}$ gives $043$ on $(6,10,16)$ in the
first order and $451$ on $(10,16,6)$ in the second.
\end{proof}

\begin{lemma}[Ordered obstructions]\label{lem:ordered}
A fixed vertex order admits a $P_2$-coloring if and only if it
contains neither pattern below.
\[
 \begin{array}{ccl}
 a<i<b<j     && aij,\ ibj\text{ are edges},\\
 i<j<k<t<u   && ijk,\ ikt,\ itu\text{ are edges}.
 \end{array}
\]
\end{lemma}
\begin{proof}
In the first pattern $ij$ is a last pair and a middle pair. In the
second, the colors of $ij,ik,it,iu$ strictly increase. Both are
impossible by Figure~\ref{fig:walk}. Conversely, for every edge
$i<j<k$ draw a directed arc from $ij$ to $ik$. A walk retains the
smaller endpoint and increases the larger one. The second exclusion
bounds its length by two. The first ensures that no last pair receives
an arc. Thus the longest incoming walk lengths give a coloring.
\end{proof}

\begin{lemma}[Finite order check]\label{lem:noorder}
Every order on $F_{17}$ contains one of the two patterns.
\end{lemma}
\begin{proof}
Here are the full rules for reproducing the finite calculation.
Use one Boolean variable per unordered pair, with $[ij]$ meaning
$i$ precedes $j$ and $[ji]=\neg[ij]$. For each numerical triple
$i<j<k$ include the disjunction of $[ij],[jk],[ki]$ and the
disjunction of their three negations. This forbids both cyclic
triangles. For every tuple of distinct labels with the edges of one
of Lemma~\ref{lem:ordered}'s patterns, include the corresponding clause
\[
 [ia]\vee[bi]\vee[jb],\qquad
 [ji]\vee[kj]\vee[tk]\vee[ut],
\]
respectively. Include all labelings, regardless of numerical order.
There are $136$ variables and $5\,158$ clauses. A satisfying assignment
is a transitive tournament avoiding the patterns, and conversely.

Starting with no assignments, discard true clauses and false literals.
If any clause is empty, return failure. Force the literal of a
one-literal clause and repeat until none remains. If all clauses
disappear, return success. Otherwise let $s(l)$ be the sum of
$6^{4-j}$ over residual clauses of length $j$ containing literal $l$.
Choose the numerical pair $i<j$ maximizing
$(1+s([ij]))(1+s([ji]))$, breaking ties lexicographically.
Return the disjunction of the two recursive answers obtained by
setting $[ij]$ true and false. Each split exhausts both possibilities
and each forced assignment is necessary. The recursion returns
failure in $469$ calls including the root ($234$ splits and $235$
contradictions). This is \texttt{orders} in \texttt{verify\_0A.py}.
The companion also gives a separately checkable Lean proof of the
contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Lemmas~\ref{lem:ordered} and~\ref{lem:noorder} rule out $P_2$.
Lemmas~\ref{lem:walk} and~\ref{lem:color} now give both hypotheses
of Lemma~\ref{lem:two}. Apply Lemma~\ref{lem:quad} with $r=2$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:minimal}]
For $F^-$ the two patterns of Lemma~\ref{lem:ordered} occur on
$704$ ordered quadruples and $1\,018$ ordered quintuples. Together
with $2\binom{17}{3}$ transitivity clauses they give $3\,082$ clauses.
The search in Lemma~\ref{lem:noorder} returns failure in $1\,133$
calls. Thus $F^-$ has no $P_2$-coloring.

For each edge $e$ of $F^-$, the file \texttt{deletions81.txt}
gives an order of $F^-\setminus\{e\}$. Process its edges $i<j<k$ by increasing
position of $k$, starting all pair colors at zero and replacing
$\chi(ik)$ by $\max\{\chi(ik),1+\chi(ij)\}$. This computes the
longest incoming walks of Lemma~\ref{lem:ordered}. In all $81$
orders the resulting colors satisfy $\chi(ij)<\chi(ik)\le2$ and
$\chi(jk)=0$ on every remaining edge, as checked by
\texttt{verify\_81.py}.

Now let $H\subseteq F_{17}$ have $m\ge1$ edges. All four upper
colorings of Lemma~\ref{lem:color} restrict to $H$. If $H$ has no
$P_2$-coloring, Lemma~\ref{lem:two} gives
$\pi_u(H)=\lambda(P_2)=\pi_u(F_{17})$.

Otherwise fix a $P_2$-coloring of $H$ and let $T$ be any palette
that fails to color $H$. By the upper-bound argument of
Lemma~\ref{lem:two}, after reversing $T$ if necessary we have a
homomorphism $T\to P_2$. Reversal preserves both $d(T)$ and failure
to color $H$. Let $a,b,c$ be the proportions of colors mapping to
$0,1,2$, respectively. The products of fibers over $010,020,120$
have respective masses
\[
 M_1=a^2b,\qquad M_2=a^2c,\qquad M_3=abc.
\]
All words of $T$ lie in these products. We claim that the missing
mass satisfies
\[
 \Delta=\sum_i M_i-d(T)\ \ge\ \frac{1}{m}\min_i M_i .
\]
This holds trivially if a fiber is empty. Otherwise lift the fixed
coloring by choosing independently for each unordered pair a uniform
color in its fiber. An edge of type $i$ samples its product uniformly
because its three pairs are distinct, even when two colors agree.
It fails with probability at most $\Delta/M_i$. Every lift fails on
some edge, so the union bound gives $1\le m\Delta/\min_i M_i$.
No independence between edges is needed.

By the proof of Lemma~\ref{lem:quad}, the unique maximizer of
$\sum_i M_i$ has $b=c=y_*/2$ and $a=1-y_*$, all positive.
Thus the continuous function $\sum_i M_i-\min_i M_i/m$ has maximum
strictly below $\lambda(P_2)$ on the compact simplex. This uniform
bound on $d(T)$ gives $\pi_u(H)<\pi_u(F_{17})$ by~\eqref{eq:lam}.

For $m\le80$ put $y=b+c$. If $a\le1/2$, then
$d(T)\le g_2(y)\le g_2(1/2)=5/32$ since $g_2$ decreases on
$[1/2,1]$ by Lemma~\ref{lem:quad}. Otherwise $\min_i M_i=abc$,
and $bc\le y^2/4$ gives
\[
 d(T)\le a^2y+\tfrac{79}{80}abc
       \le y(1-y)(1-241y/320).
\]
For $C=241/320$ the last cubic attains its maximum on $[0,1]$ at
$y=(1+C+\sqrt{1-C+C^2})^{-1}$ by differentiation. The maximum
lies between $0.168184666547$ and $0.168184666548$, hence exceeds
$5/32$. The rational interval check in Section~\ref{sec:verify}
also gives $0.168184667<\pi_u(F_{17})$. Apply~\eqref{eq:lam} again.

Every vertex of $F^-$ lies in an edge, so every proper subgraph
omits an edge and inherits one of the $81$ deletion colorings.
This proves both minimality claims. Every graph between $F^-$ and
$F_{17}$ contains the obstruction $F^-$. Restoring any
subset of the $26$ deleted edges gives $2^{26}$ labeled graphs,
and the edge counts $81$ through $107$ distinguish at least $27$
isomorphism classes.
\end{proof}

\begin{corollary}\label{cor:unweighted}
No finite unweighted palette attains $\pi_u(F_{17})$. In every
sequence of unweighted palettes approaching this density the number
of colors tends to infinity.
\end{corollary}
\begin{proof}
For any fixed bound on the number of colors the possible densities
form a finite set of rationals. The limit is outside that set.
\end{proof}

\section{Realizing a list of tests by one graph}\label{sec:kklt}

For general $r$ we have no need to guess an edge table. KKLT gives
an existence criterion. We verify it once in a form that will also
work for the block palettes. The distinction between a word and its
reverse matters here, even though reversing a vertex order is free.

The product of palettes has tuples of colors as colors, and a word
belongs to the product when it does so in every coordinate. To form
$\sym T$, give each color two versions, unprimed and primed. Put
a word of $T$ on the pairs of an increasing triangle and permute
its vertices. Read off the resulting word, priming the color of each
pair whose endpoints changed relative order. For example, the word
$(x,y,z)$ produces
\[
 (x,y,z),\quad(y,x,z'),\quad(x',z,y),\quad
 (z,x',y'),\quad(y',z',x),\quad(z',y',x').
\]
All six permutations are used for each word.

\paragraph{The external realization theorem.}
By KKLT~\cite[Theorem~16]{KKLT}, there is a single $3$-graph admitting
all of $Q_1,\ldots,Q_l$ and failing to admit $P$ if and only if,
for every $i$, the palette
\begin{equation}\label{eq:mixed}
             Q_i\times\prod_{j\ne i}\sym Q_j
\end{equation}
maps to neither $P$ nor $\rev P$. We use only sufficiency.

\begin{lemma}[A map into each mixed product]\label{lem:mixed}
Suppose a finite nonempty list $\mathcal A$ of palettes satisfies~\eqref{eq:dual}, and
each member has a word. If each member and its reverse map into the
symmetrization of every palette having a word, then $\lambda(P)\in\spec$.
\end{lemma}
\begin{proof}
Take the list of all $Q_{AB}$ from Lemma~\ref{lem:two}. By applying
\eqref{eq:dual} to $T=P$, we have $A\nm P$ and $B\nm P$.
So $Q_{AB}$ cannot map to $P$ by its first component, or to
$\rev P$ by its second. Map the distinguished $Q_i$ into
\eqref{eq:mixed} by the identity in coordinate $i$ and the assumed
maps on the two components in each other coordinate. Composing
with a map out of the product would contradict one of the two
exclusions. KKLT gives the graph and Lemma~\ref{lem:two} its density.
\end{proof}

\begin{corollary}\label{cor:family}
For every $r\ge2$, $\lambda(P_r)$ belongs to $\spec$. These values
strictly increase and are irrational precisely when $3r^2+1$ is
nonsquare. In particular they are irrational for $r\equiv2,3\pmod5$,
whereas $\lambda(P_4)=9/50$.
\end{corollary}
\begin{proof}
In the six words above, the first and third share $y$ in positions
two and three. The first and second give a two-cycle, which supports
walks of any length. These facts give maps of $G_1$ and $G_2$.
Reversing a permuted triangle reverses its word and toggles every
prime, so toggling gives the maps of the reversed tests as well.
Apply Lemmas~\ref{lem:walk} and~\ref{lem:mixed}. The function $g_r$
in Lemma~\ref{lem:quad} increases strictly with $r$ at each interior
point. Evaluate at the preceding maximizer. The radical coefficient
is positive, and $D_r\equiv3\pmod5$ in the two stated classes.
For $r=4$ one has $D_r=49$.
\end{proof}

\section{Block palettes}\label{sec:blocks}

For a palette with only the rule $a<b$, equal weights are optimal.
We make the preferred weights vary by adding one restriction. When
the third color is high, an increase ending in a high block must
enter it from outside. This rule retains a rank description, yet
every different block size contributes a different denominator to
the optimization.

\subsection{The word rule and its witnesses}

Let $q,m,n_1,\ldots,n_m$ be positive integers. Number the
$N=q+\sum_j n_j$ colors from $0$ to $N-1$. The first $q$ colors
are low and the remaining colors are high, in consecutive blocks
$I_j$ of sizes $n_j$. Write $s(b)=\min I_j$ for $b\in I_j$. In
$P=P(q;n_1,\ldots,n_m)$ the word rule is
\begin{equation}\label{eq:rule}
       a<b,\qquad \text{and if } b,c\ge q,\quad a<s(b).
\end{equation}

\begin{lemma}[Nested ranks]\label{lem:block}
For a palette $T$ on $C$, set $L_0=C$. For $0\le i<N$ put $b\in L_{i+1}$
if some $(a,b,c)\in T$ satisfies
\begin{equation}\label{eq:rank}
 a\in L_i\quad\text{or}\quad
 \bigl(i\ge q,\ a\in L_{s(i)},\ c\in L_q\bigr).
\end{equation}
Then $L_0\supseteq\cdots\supseteq L_N$, and $T\to P$ if and only if
$L_N$ is empty.
\end{lemma}
\begin{proof}
All sets on the right have already been defined. For nesting,
$L_1\subseteq L_0$ is immediate. At step $i>0$ the first alternative
implies its predecessor by induction. At $i=q$ the second alternative
gives $a\in L_q\subseteq L_{q-1}$, the preceding first one, since $s(q)=q$. For $i>q$ it
implies the preceding second one by $s(i-1)\le s(i)$ and nesting
through level $i$.

If $L_N$ is empty, let $\rho(b)$ be the last index containing $b$.
For any word put $i=\rho(b)$. Failure of the first alternative gives
$\rho(a)<i$. When $i,\rho(c)\ge q$, failure of the second gives
$\rho(a)<s(i)$. These are exactly~\eqref{eq:rule} for the images.

Conversely, under any map $\phi:T\to P$ the images of $L_i$ are at
least $i$, by induction from $0$. The first alternative forces
$\phi(b)>\phi(a)\ge i$. In the second, $\phi(a)\ge s(i)\ge q$
and $\phi(c)\ge q$. Thus $\phi(b)$ is high. If $\phi(b)\le i$,
then $s(\phi(b))\le s(i)\le\phi(a)$, contrary to~\eqref{eq:rule}.
This proves the induction and forces $L_N=\varnothing$.
\end{proof}

A rooted ordered binary tree in which every internal node has two
children defines a palette. Use its nodes as colors and give each
internal node the word (left child, node, right child). Level zero
has the single leaf as its witness. For level $i+1$ join fresh copies
of two witnesses below a new root, choosing their levels as
$(i,0)$ or, when $i\ge q$, $(s(i),q)$. By induction on~\eqref{eq:rank},
$b\in L_i$ precisely when a level-$i$ witness maps to $T$ with root
image $b$. The choice of fresh copies makes the child maps independent,
even if some of their images agree.

\begin{proposition}\label{prop:block}
Every block palette $P(q;n_1,\ldots,n_m)$ has $\lambda(P)\in\spec$.
\end{proposition}
\begin{proof}
The finite list of level-$N$ witnesses satisfies~\eqref{eq:dual}
by Lemma~\ref{lem:block}. Fix one word in a target palette.
In its six symmetrized words every primed or unprimed version of
each color occurs in the middle. Indeed, place the two endpoints of
the corresponding pair first and last in either order. Both outside
colors are again among these versions. Thus we can assign any such
color to the root and recursively choose colors for its children.
This works also for the reflected tree, which represents the reverse
palette. Lemma~\ref{lem:mixed} applies.
\end{proof}

\subsection{Only one mass remains free}

Put $z=\sum_{b\ge q}p_b$ and $u_j=\sum_{b\in I_j}p_b$. It is convenient
to minimize the loss $1-2w(P,p)$, since the probability of an increase
is half the probability that two draws differ.

\begin{lemma}[Fixed high mass]\label{lem:loss}
For fixed $z\in[0,1]$ the least loss is
\begin{equation}\label{eq:loss}
 f_q(z)=\frac{(1-z)^2}{q}+H(z),\qquad
 H(z)=\frac{z^2}{S(z)},\qquad S(z)=\sum_{j=1}^m\frac{n_j}{1+(n_j-1)z}.
\end{equation}
Every minimizer $t$ of $f_q$ on $[0,1]$ is interior, and
$2\lambda(P)=1-f_q(t)$ with $0<f_q(t)<1/q$.
\end{lemma}
\begin{proof}
The loss from the comparison alone is $\sum_b p_b^2$. The deleted
words add $z\sum_j(u_j^2-\sum_{b\in I_j}p_b^2)$, because they use
a within-block increase followed by a high draw. The coefficient
of each high color square in the combined expression is $1-z\ge0$.
Equal splitting among low colors and within each high block therefore
minimizes the loss for fixed masses, giving
\[
 \frac{(1-z)^2}{q}+\sum_j w_j u_j^2,\qquad
 w_j=\frac{1+(n_j-1)z}{n_j}.
\]
Cauchy--Schwarz gives $z^2\le(\sum_jw_j u_j^2)(\sum_j1/w_j)$.
Equality holds for $u_j=z/(w_j S(z))$. This proves~\eqref{eq:loss}.
Now $S>0$ and $S'\le0$ on the interval, so
$f_q'(0)=-2/q$ and $f_q'(1)=H'(1)>0$. The positive minimum is
attained inside and is strictly less than $f_q(0)=1/q$.
\end{proof}

\section{Prescribing the degree}\label{sec:degree}

We give the critical equation degree $d$ and recover its minimizing
root from the density. Recovery works even when the equation factors,
a point we will need for the two exceptional cubic parameters.

For $d\ge2$ put $m=\lceil d/2\rceil$. Choose consecutive block sizes in decreasing order,
\begin{equation}\label{eq:sizes}
 (n_1,\ldots,n_m)=
 \begin{cases}
   (m+2-j)_{j=1}^m,&d=2m,\\
   (m+1-j)_{j=1}^m,&d=2m-1.
 \end{cases}
\end{equation}
Write $S=P_*/Q_*$, where
\[
 Q_*(z)=\prod_j(1+(n_j-1)z),\qquad
 P_*(z)=\sum_j n_j\prod_{i\ne j}(1+(n_i-1)z).
\]
In particular $P_*$ has degree $m-1$ with positive leading coefficient.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[draw=ink,text=ink,font=\small,x=1cm,y=1cm]
\foreach \x/\n/\title/\col in {0/3/{\text{low}}/ink!9,3.88/4/{I_1}/teal!16,8.93/3/{I_2}/teal!10,12.81/2/{I_3}/teal!16}{
  \pgfmathtruncatemacro{\last}{\n-1}
  \draw[fill=\col,rounded corners=2pt] (\x,0) rectangle ++(1.13*\n,.69);
  \node at (\x+.565*\n,1.06) {$\title$};
  \foreach \j in {0,...,\last} \fill[ink] (\x+.565+1.13*\j,.345) circle (2.25pt);
}
\node at (7.52,-.45) {$P(3;4,3,2)$\qquad A high last color forbids increases within each $I_j$.};
\begin{scope}[shift={(0,-2.7)}]
\draw[ink!65,-{Stealth[length=4pt]}] (0,0)--(15,0) node[right] {$z$};
\foreach \x/\i in {3.6/1,7.55/2}{
 \draw[rust,densely dashed] (\x,-1.49)--(\x,1.48);
 \node[rust,below=0pt] at (\x,-1.49) {$\xi_{\i}$};
}
\draw[ink!55] (10.54,-.13)--(10.54,.13) node[below=6pt] {$0$};
\draw[ink,line width=1.05pt] (.26,-1.28) .. controls (.65,-.45) and (1.04,-.26) .. (1.75,0)
 ..controls (2.47,.27) and (2.85,.29) .. (3.29,1.45);
\draw[ink,line width=1.05pt] (3.94,-1.45) ..controls (4.25,-.43) and (4.77,-.25) .. (5.56,0)
 ..controls (6.27,.23) and (6.93,.43) .. (7.21,1.45);
\draw[ink,line width=1.05pt] (7.9,-1.45) ..controls (8.14,-.71) and (8.39,-.26) .. (8.95,0)
 ..controls (10.51,.73) and (11.48,0) .. (12.42,0)
 ..controls (13.36,0) and (14.09,.5) .. (14.65,1.36);
\foreach \x in {1.75,5.56,8.95} \fill[teal] (\x,0) circle (2.55pt);
\draw[teal,fill=white,line width=1pt] (12.42,0) circle (4.1pt);
\fill[teal] (12.42,0) circle (1.65pt);
\node[below=4pt] at (12.42,0) {$t$};
\node[teal,below=17pt] at (12.42,0) {double zero};
\node at (11.6,1.25) {$f_q(z)-f_q(t)$};
\end{scope}
\end{tikzpicture}
\caption{The even case with three high blocks. Below, the dashed
lines mark the two zeros of $S$, which are poles of $f_q$. Three
negative crossings and a tangency at $t$ account for all five roots
after clearing denominators. The horizontal scale is schematic.}
\label{fig:poles}
\end{figure}

\begin{lemma}[Interlacing]\label{lem:poles}
The polynomials $P_*,Q_*$ are coprime. The $m-1$ roots of $P_*$
are simple and negative. At each such root $\xi$ the residue of
$f_q$ is negative.
\end{lemma}
\begin{proof}
Each nonsingleton contributes a distinct negative pole of $S$ with
positive residue $n_j/(n_j-1)$. No pole cancels. Between successive
poles $S$ decreases strictly from $+\infty$ to $-\infty$, with
$S'<0$. For even $d$ these gaps give $m-1$ roots. For odd $d$ the
singleton contributes $1$, so $S(-\infty)=1$ and there is one more
root to the left of the first pole, again giving $m-1$ in total.
For $m=1$ the numerator is constant. At each zero $\xi$ the residue
of $z^2/S(z)$ is $\xi^2/S'(\xi)<0$.
\end{proof}

\begin{lemma}[The critical equation]\label{lem:critical}
Let $A=z^2Q_*$, $D=A'P_*-AP_*'$ and $U=2(z-1)P_*^2$.
Every minimizing $t$ satisfies
\begin{equation}\label{eq:G}
                    G(t,q)=0,\qquad G(z,q)=U(z)+qD(z).
\end{equation}
For all $q\ge1$ the degree in $z$ is $d$. For a density-one set of
positive integers $q$ the polynomial is irreducible over~$\Q$.
\end{lemma}
\begin{proof}
Since $H=A/P_*$, multiplication of $f'_q$ by $qP_*^2$ gives $G$.
The degree of $A$ is $m+2$ in the even case and $m+1$ in the odd
case. Hence $D$ has degree $\deg A+\deg P_*-1=d$ with positive
leading coefficient, since $\deg A>\deg P_*$. Also $U$ has degree
$2m-1$ with positive leading coefficient. No leading terms cancel
when $q>0$.

At a zero of $P_*$ we have $D=-AP_*'\ne0$ by Lemma~\ref{lem:poles}
and $P_*(0)>0$. Also $D(1)=P_*(1)^2H'(1)>0$. Thus $\gcd(U,D)=1$.
As a polynomial in $q$ over $\Q[z]$, $G$ is primitive and linear,
so it is irreducible in $\Q[z,q]$ by Gauss's lemma. In particular
it is irreducible over $\Q(q)$ as a polynomial in $z$.

Remove any integer content and apply Castillo and
Dietmann~\cite[Corollary~2]{CD} with one parameter. The generic
Galois group acts transitively on the $d$ roots. Each intransitive
subgroup therefore has index at least two. Their bound gives
$O_{d,\varepsilon}(X^{1/2+\varepsilon})$ reducible specializations
among $1\le q\le X$. Taking $0<\varepsilon<1/2$ proves the assertion.
\end{proof}

\begin{lemma}[Recovery of the weight]\label{lem:recover}
For every positive integer $q$ the minimizer $t$ is unique and
$\Q(\lambda(P))=\Q(t)$.
\end{lemma}
\begin{proof}
Put $\lambda=\lambda(P)$ and form the polynomial
\[
 B(z)=P_*(z)\bigl(f_q(z)-f_q(t)\bigr)
     =A(z)+P_*(z)\bigl((1-z)^2/q-1+2\lambda\bigr).
\]
Positive leading coefficients give degree $m+2$ for even $d$ and
$m+1$ for odd $d$. By Lemma~\ref{lem:poles}, $f_q-f_q(t)$ goes
from $-\infty$ to $+\infty$ between consecutive poles. It also has
a zero between the last pole and $0$, since $f_q(0)>f_q(t)$.
This gives $m-1$ distinct negative roots, counting none if $m=1$.
For even $d$ we have $f_q(z)\sim c z^3\to-\infty$ as
$z\to-\infty$, with $c=(\sum_j n_j/(n_j-1))^{-1}>0$. Hence there
is another root to the left of the first pole (use $0$ as the
right endpoint if $m=1$). The stationary root $t$ counts at least twice. This
exhausts the degree, so $t$ is the only multiple root and is exactly
double, as in Figure~\ref{fig:poles}. Every minimizer must be such
a root. The monic gcd of $B$ and $B'$ over $\Q(\lambda)$ is therefore
$z-t$. This gives $t\in\Q(\lambda)$, while $\lambda\in\Q(t)$
by~\eqref{eq:loss}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Use~\eqref{eq:sizes} and take the successful $q$ of
Lemma~\ref{lem:critical} in increasing order. The minimizing root
has degree $d$, hence so does the value by Lemma~\ref{lem:recover}.
Each value lies in $\spec$ by Proposition~\ref{prop:block}.
Increasing $q$ strictly decreases $f_q$ at the previous interior
minimum, and the minimum lies between $0$ and $1/q$. Thus the values
increase strictly to $1/2$.
\end{proof}

One can choose the parameters deterministically by testing successive
$q$ for irreducibility. For instance, after removing content, any
proper integral factor of degree at most $\lfloor d/2\rfloor$ can be
recovered by interpolation from its values at $\lfloor d/2\rfloor+1$
integers where $G$ is nonzero. There are finitely many signed divisors
to try at each point. For $2\le d\le30$ the first parameter already
works.

\begin{table}[htbp]
\centering
\caption{Primes $p$ certifying irreducibility of the primitive part
of $G(z,1)$ for the sizes in~\eqref{eq:sizes}.}\label{tab:primes}
\smallskip
\begin{tabular}{@{}crrrrrrrrrr@{}}
\toprule
$d$&2&3&4&5&6&7&8&9&10&11\\
$p$&11&5&11&53&73&11&71&11&29&29\\
\midrule
$d$&12&13&14&15&16&17&18&19&20&21\\
$p$&11&19&11&167&89&43&19&41&163&13\\
\midrule
$d$&22&23&24&25&26&27&28&29&30&\\
$p$&103&19&37&43&271&19&29&43&653&\\
\bottomrule
\end{tabular}
\end{table}

\begin{samepage}
For each entry of Table~\ref{tab:primes}, let $g$ be that primitive
part reduced modulo $p$. The finite checks are $\deg g=d$ and
\[
 \gcd(g,z^{p^i}-z)=1\qquad (1\le i\le\lfloor d/2\rfloor).
\]
To reproduce them, start at $z$, repeatedly take the $p$th power
modulo $g$, and subtract $z$ for each gcd. Any reducible $g$ has an
irreducible factor of some degree $i$ in the displayed range. In its
residue field of order $p^i$ every element satisfies $x^{p^i}=x$,
contradicting the corresponding gcd. Degree preservation now gives
irreducibility over $\Q$.
\end{samepage}

\section{The cubic family}\label{sec:cubic}

Two high blocks of sizes $2$ and $1$ give a particularly simple
equation. We can locate every parameter for which it factors by
looking for a rational root anywhere on the line, including negative
roots far from the optimizing interval.

Here $S(z)=(3+z)/(1+z)$, and~\eqref{eq:G} after division by two is
\begin{equation}\label{eq:cubic}
               (q+1)(z^3+5z^2+3z)=9 .
\end{equation}
The left side increases strictly on $[0,1]$ and crosses $9$ once.

\begin{lemma}[Four colors]\label{lem:four}
The value $\lambda(P(1;2,1))$ is the positive root of
$L(X)=4X^3+152X^2+288X-117$ and has degree three.
\end{lemma}
\begin{proof}
The only extra restriction on $a<b$ is that $(a,b)=(1,2)$ requires
$c=0$. Of the $24$ words with $a<b$, exactly $21$ remain.
For high mass $z$ the maximizing vector from Lemma~\ref{lem:loss} is
\[
 \left(1-z,\frac{z}{3+z},\frac{z}{3+z},\frac{z(1+z)}{3+z}\right),
 \qquad w=\frac{3z-z^2-z^3}{3+z}.
\]
At the stationary point $t$ the quotient equals the derivative of
its numerator, so $\lambda=3-2t-3t^2$. Direct multiplication gives
\[
 L(3-2z-3z^2)=(2z^3+10z^2+6z-9)(-54z^3+162z^2+126z-247).
\]
The first factor vanishes at $t$. Since $L(0)<0$ and $L'>0$ on
$[0,\infty)$, the positive root is unique. Modulo $5$ the evaluations
at $0,1,2,3,4$ are $3,2,4,3,3$, respectively. This cubic retains
degree and has no root, proving irreducibility.
\end{proof}

For clarity, the level tests for these four colors reduce to two
trees of four words each. In~\eqref{eq:rank} the second alternative
is redundant when $s(i)=i$. The only choice occurs at $i=2$, where
one may use a level-two left child or two level-one children. The
level-four root then extends the resulting left path or fork by
one word. Pairing the two trees with their reverses gives the four
tests used in the formal proof.

\begin{lemma}[All rational critical roots]\label{lem:exceptions}
For integers $q\ge1$ the only rational solutions $(q,z)$
of~\eqref{eq:cubic} are $(8,-1)$ and $(63,-3/4)$.
\end{lemma}
\begin{proof}
Write $z=a/b$ in lowest terms, $b>0$, and put
$u=a(a^2+5ab+3b^2)$. Then $(q+1)u=9b^3$ and $u\equiv a^3\bmod b$.
Thus $u$ is a positive divisor of $9$. For $a>0$ the least possible
$u$ is $9$, attained only at $a=b=1$, which gives $q=0$.
Hence $a=-k$ with $k>0$ dividing $u$. The denominator satisfies
\[
 3b^2-5kb+k^2+u/k=0,\qquad
 b=\frac{5k\pm\sqrt{13k^2-12u/k}}6 .
\]
For $k=1$ and $u=1,3,9$ the discriminants are $1,-23,-95$.
For $k=3$ and $u=3,9$ they are $105,81$. For $k=u=9$ it is
$1041$, strictly between $32^2$ and $33^2$. The integral choices
are $(k,u,b)=(1,1,1),(3,9,1),(3,9,4)$. The middle choice gives
$q=0$, and the others give the stated solutions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
Proposition~\ref{prop:block} gives membership and Lemma~\ref{lem:four}
the specified value. A cubic over $\Q$ is reducible precisely when
it has a rational root. At the two exceptions of
Lemma~\ref{lem:exceptions} the primitive polynomials factor as
\[
 \begin{array}{rll}
 q=8  & (z+1)(z^2+4z-1),       &\Delta=20,\\
 q=63 & (4z+3)(16z^2+68z-3),   &\Delta=4816 .
 \end{array}
\]
The positive root lies in the quadratic factor, whose discriminant
is nonsquare in each case. Lemma~\ref{lem:recover} transfers the
degrees, including both drops, to the densities.
\end{proof}

\section{A binary tree and a tower of radicals}\label{sec:tower}

We now replace the one-sided comparison by a symmetric rule. A
color in the middle need only beat the smaller of its two neighbors.
This change has two consequences. The obstruction branches into two
independent subtrees, and reversing an order does not change the rule.
We will exploit the second fact to build graphs without KKLT.

For $h\ge0$ let
\[
             S_h=\{(a,b,c)\in\{0,\ldots,h\}^3:b>\min(a,c)\}.
\]
Let $T_s$ be the palette of the full binary tree of height $s$,
including its leaves. Number the root $1$ and the children of $b$
by $2b,2b+1$. Thus the colors are $1,\ldots,2^{s+1}-1$ and
\[
                   T_s=\{(2b,b,2b+1):1\le b<2^s\}.
\]
Write $J_s$ for the ordered $3$-graph on $0,\ldots,2^s$ obtained by
bisecting the whole interval and then its halves recursively. Each
nonunit interval contributes the edge consisting of its endpoints
and midpoint. Label the whole interval $1$ and the two halves of
interval $b$ by $2b,2b+1$. A pair of endpoints represents its
interval. For $s\ge1$ these pairs, including those of unit intervals,
are exactly the pairs used by the edges. Thus reading $J_s$ in its
given order gives the word pattern $T_s$.

\begin{lemma}[Tree ranks]\label{lem:tree}
A palette $T$ admits a homomorphism to $S_h$ precisely when
$T_{h+1}\nm T$. Consequently, if a graph $F$ admits $T_{h+1}$
but fails to admit $S_h$, then $\pi_u(F)=\lambda(S_h)$.
\end{lemma}
\begin{proof}
In a map from $T_s$ to $S_h$, induction up the tree forces the
root image to be at least $s$. Conversely, suppose $T_{h+1}\nm T$.
Assign to each color $x$ the greatest height $\rho(x)$ of a tree
mapping to $T$ with root image $x$. Height zero is always available,
and restriction to the top $m$ levels of internal nodes, keeping
the nodes at depth $m$ as leaves, witnesses every smaller height $m$.
In particular $\rho(x)\le h$.

For $(a,b,c)\in T$ restrict the witnesses for $a,c$ to
$m=\min(\rho(a),\rho(c))$. Give the two source trees disjoint
color sets and attach them under a fresh root mapped to $b$.
Their images may overlap. This witnesses $\rho(b)\ge m+1$ and
proves that $\rho$ maps to $S_h$. Now every palette failing to
color $F$ must exclude a map from $T_{h+1}$, hence maps into
$S_h$. Push weights forward for the upper bound and use cloning
for the lower bound in~\eqref{eq:lam}.
\end{proof}

\begin{lemma}[Ordered trees]\label{lem:ordtree}
An order on a $3$-graph admits an $S_h$-coloring exactly when it
contains no increasing copy of $J_{h+1}$.
\end{lemma}
\begin{proof}
Process pairs by increasing interval length and put
\[
 R(i,k)=\max\bigl(\{0\}\cup
 \{1+\min(R(i,j),R(j,k)):i<j<k,\ ijk\text{ an edge}\}\bigr).
\]
Any coloring dominates these ranks by induction. The ranks themselves
work if none exceeds $h$. For every $s\ge0$, $R(i,k)\ge s$ is
equivalent to a copy of $J_s$ with endpoints $i,k$. For the forward
direction take a witnessing $j$ and join the two height-$(s-1)$
copies. Their intervals meet only at $j$, so all $2^s+1$ vertices
are distinct. The converse follows from the same recurrence, with
the pair itself as the height-zero case.
\end{proof}

\subsection{The maximum and its field}

\begin{lemma}\label{lem:rec}
If $a_h=\lambda(S_h)$, then $a_0=0$, $a_h<2/3$, and
\[
                   a_h=\frac{2}{\sqrt{27(1-a_{h-1})}}\qquad(h\ge1).
\]
\end{lemma}
\begin{proof}
There are no words at height zero. Let $y$ be the mass of the
positive colors. A positive middle draw and at least one zero
outside contribute $y(1-y^2)$. Conditional on all three being
positive, subtract one from each color to recover the preceding
palette. We can use its optimal weights scaled by $y$. Hence
\[
 a_h=\max_{0\le y\le1}\bigl(y-(1-a_{h-1})y^3\bigr).
\]
If $a_{h-1}<2/3$, the derivative vanishes at
$y=(3(1-a_{h-1}))^{-1/2}<1$ and changes from positive to negative.
The value there is $2y/3$, proving both assertions inductively.
\end{proof}

Set $\mu_h=3a_h/2$. Then
\[
           \mu_0=0,\qquad \mu_h=(3-2\mu_{h-1})^{-1/2}\quad(h\ge1).
\]
This is exactly Liu and Pikhurko's sequence of pattern Lagrangians
for ordinary Tur\'an densities of finite families. They prove the
recursion in~\cite[Proposition~3.1]{LP} and the degree $2^h$
in~\cite[Lemma~3.2(e)]{LP}. Since $\Q(a_h)=\Q(\mu_h)$, their
result gives the next lemma. We include an alternative self-contained
proof using the $3$-adic valuation.

\begin{lemma}[Successive quadratic extensions]\label{lem:val}
For every $h\ge0$, the field $\Q(a_h)$ has degree $2^h$.
\end{lemma}
\begin{proof}
Start with $K_0=\Q$ and its $3$-adic valuation $v$, normalized
by $v(3)=1$ and $v(0)=+\infty$. Put $K_j=K_{j-1}(a_j)$.
We show that each extension doubles the degree, with value group
$2^{-j}\mathbb Z$ and, for $j\ge1$,
\[
                   v(a_j)=-1+(-1/2)^j .
\]
The first radicand $4/27$ has value $-3$, hence is not a square.
At step $j\ge1$, $v(a_j)$ is negative with exact denominator $2^j$.
Thus $v(1-a_j)=v(a_j)$ and the next radicand
$R=4/(27(1-a_j))$ has value $-3-v(a_j)$, an odd multiple of
$2^{-j}$. This again excludes a square.

For completeness, when $u^2=R$ in either step, extend the valuation by
\[
           v(A+Bu)=\min\{v(A),v(B)+v(R)/2\}.
\]
The two finite values lie in different cosets of the old value
group. In a product of nonzero elements the unique least term
comes from multiplying the two least terms. Replacing $u^2$ by $R$
preserves that value, so it cannot cancel. This proves multiplicativity,
and the inequality for sums holds coefficientwise. The new group is
$2^{-(j+1)}\mathbb Z$. Starting with $v(a_1)=-3/2$, the recurrence
$v(a_{j+1})=(-3-v(a_j))/2$ gives the claimed formula. Finally
$a_j=1-4/(27a_{j+1}^2)$, so $K_h=\Q(a_h)$.
\end{proof}

\paragraph{Monotone blocks.}
For $s=h+1$ and $k=2^s+1$, Lamaison~\cite[Lemma~6.3]{Lam} gives a
linear $k$-graph on an ordered set such that every other order is
monotone on some edge. Placing a natural copy of $J_s$ on each
edge gives a $T_s$-coloring since no pair is shared. Reflection
preserves $J_s$, so Lemma~\ref{lem:ordtree} excludes $S_h$.
Jiang, Lamaison and Ouyang~\cite[Theorem~1.9]{JLO} bound the minimum
numbers of vertices and edges for this weak Erd\H{o}s--Szekeres
property in linear hypergraphs. We obtain polynomial order in $k$
by prescribing only the interval pairs of $J_s$, allowing copies
to share pairs.

\section{A polynomial-size construction over finite fields}\label{sec:field}

Fix $h\ge1$, $s=h+1$ and $k=2^s+1$. For a prime $p\ge 2^{s+1}-1$
and a positive integer $D$, put $M=p^D$. Order $\FF_p^D$ by
$\sum_{i=0}^{D-1}x_i p^i$ using representatives $0,\ldots,p-1$.
Give each pair the label
\[
                 c(x,y)=1+(\langle x,y\rangle\bmod p).
\]
Define $F(h;p,D)$ by taking \emph{all} triples $x<y<z$ with
\begin{equation}\label{eq:field}
 (c(x,y),c(x,z),c(y,z))=(2b,b,2b+1)
                 \quad\text{for some }1\le b<2^s.
\end{equation}
All $2^{s+1}-1$ tree labels are available. Only after defining the
edges, recolor pairs with larger labels by $1$. Such pairs occur
in no edge, so this gives a $T_s$-coloring in natural order.

\begin{proposition}\label{prop:general}
Let $p$ be the least prime greater than $8k$. Every order of
$F(h;p,8)$ contains an increasing copy of $J_s$.
\end{proposition}

We first separate $k$ sets of vertices in both the natural order
and the proposed order, up to reversal. We then select a vertex
from each set. The order in which we make these choices will keep
the number of simultaneous inner-product conditions small.

\begin{lemma}[Five rectangles]\label{lem:chunks}
Let two orders be given on $M$ points. If $k,t$ are positive integers
and $M>5k^2t$, there are $k$ sets of size at least $t$ such that
every point of each set precedes every point of the next in both
orders, after possibly reversing the second order.
\end{lemma}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,draw=ink,text=ink,font=\small,
  lab/.style={fill=white,inner sep=.8pt,font=\scriptsize},
  span/.style={line width=.7pt}]
\foreach \k/\dx/\yy/\height in {4/1.37/2.83/1.32,8/.91/.04/1.87}{
 \begin{scope}[shift={({(8-\k*\dx)/2},\yy)}]
  \draw[ink!40] (0,0)--(\k*\dx,0);
  \foreach \i in {0,...,\k}{\dotsite{\i*\dx,0}{\scriptstyle\i}}
  \ifnum\k=4
    \node[anchor=east] at (-.26,.84) {$T_2$};
  \else
    \node[anchor=east] at (.58,1.47) {$T_3$};
  \fi
  \foreach \n in {1,2,4,8}{
    \ifnum\n>\k\else
    \pgfmathtruncatemacro{\last}{\n-1}
    \foreach \i in {0,...,\last}{
      \pgfmathtruncatemacro{\num}{\n+\i}
      \pgfmathsetmacro{\dy}{\height/pow(\n,.89)}
      \draw[span] (\i*\k*\dx/\n,0)
       .. controls +(0,\dy*1.333) and +(0,\dy*1.333) ..
       ({(\i+1)*\k*\dx/\n},0) node[midway,lab] {\num};
    }
    \fi
  }
 \end{scope}
}
\draw[ink!30] (8.18,-.42)--(8.18,4.25);
\begin{scope}[shift={(9.26,.17)}]
\coordinate (L) at (0,1.49);
\coordinate (R) at (5.44,2.28);
\coordinate (U) at (2.24,3.79);
\coordinate (B) at (3.34,0);
\draw[fill=ink!9,draw=ink!65] (L) rectangle (U);
\draw[fill=ink!15,draw=ink!65] (U) rectangle (R);
\draw[fill=teal!12,draw=teal] (L) rectangle (B);
\draw[fill=teal!19,draw=teal] (B) rectangle (R);
\draw[fill=white,fill opacity=.53,draw=rust,thick,dashed] (L) rectangle (R);
\foreach \x/\y/\name in {1.12/3/LU,3.84/3/UR,1.67/.76/LB,4.36/.76/BR}
  \node at (\x,\y) {$\name$};
\node[rust] at (2.77,1.88) {$LR$};
\foreach \n/\pos in {L/left,R/right,U/above,B/below}
 \fill[ink] (\n) circle (2.15pt) node[\pos=1pt] {$\n$};
\end{scope}
\end{tikzpicture}
\caption{Left, each arc is a pair and its label is a tree color.
The endpoints and midpoint of a nonunit arc form an edge of $J_s$.
Right, the coordinates are positions in the two orders. For a class
of equal marks, the four extremes determine five open rectangles
covering the remaining points. The dashed rectangle overlaps two
shaded ones.}\label{fig:tree}
\end{figure}

\begin{proof}
Call the sets in the statement chunks. Use positions as coordinates.
Mark $x$ by the maximum number
of chunks of size at least $t$ that are successively separated in
both orders and strictly before $x$ in both. Record the same length with the second
order reversed. If both lengths are always below $k$, some class of
equal marks has more than $5t$ points.

Any two members span an open rectangle with fewer than $t$ points.
Otherwise orient the second order so one corner precedes the other
in both orders. The interior points extend a longest chain before
the first corner by one chunk, increasing the mark at the second.

Take the leftmost, rightmost, highest and lowest class members
$L,R,U,B$. A nonextreme point at a height between those of $L,R$
lies in the rectangle $LR$. Above both heights it lies in $LU$ or
$UR$ according to its side of $U$. Below both it lies in $LB$ or
$BR$ according to its side of $B$. Degenerate rectangles are empty
if extremes coincide. Thus the class has at most $4+5(t-1)<5t$
points, a contradiction.
\end{proof}

\begin{lemma}[Inner-product variance]\label{lem:mix}
For nonempty $B\subseteq\FF_p^D$ put $N_a(x)=|\{y\in B:
\langle x,y\rangle=a\}|$. Then
\[
 \sum_{x\in\FF_p^D}\sum_{a\in\FF_p}
             (pN_a(x)-|B|)^2=(p^2-p)M|B|.
\]
For a specified $a$, at most $4p^2M/|B|$ points $x$ satisfy
$N_a(x)<|B|/(2p)$.
\end{lemma}
\begin{proof}
The sum of $N_a(x)^2$ over $x,a$ counts ordered pairs $y,z\in B$
together with $x$ orthogonal to $y-z$. For $y=z$ there are $M$
choices. Otherwise there are $M/p$, since one coordinate with a
nonzero coefficient is determined by the others. Thus this sum is
$M|B|+(M/p)|B|(|B|-1)$. Expand the square and use
$\sum_a N_a(x)=|B|$. Each deficient $x$ contributes more than
$|B|^2/4$ at the specified $a$, giving the bound.
\end{proof}

\paragraph{The selection step.}
Take $t=\lfloor(M-1)/(5k^2)\rfloor$, assumed positive. Apply
Lemma~\ref{lem:chunks} to the natural and proposed orders, reversing
the latter if necessary. Index the chunks $0,\ldots,k-1$ in common
order. We prescribe the tree label on each interval pair of $J_s$,
as in Figure~\ref{fig:tree}. If all these prescriptions hold, then
\eqref{eq:field} gives an increasing $J_s$ in both orders. In case
of reversal, reflect the copy by $i\mapsto k-1-i$ to obtain one
in the original proposed order.

Keep a candidate set in each unchosen chunk, initially the whole
chunk. Two positions are adjacent if their pair has a prescribed
label. Suppose the current set has size at least $l>0$ and each of
its $r$ adjacent future sets has size at least $m>0$. If $r=0$,
any candidate works. Otherwise it suffices that
\begin{equation}\label{eq:select}
                       lm>4rp^2M .
\end{equation}
Indeed, for each future set, apply Lemma~\ref{lem:mix} with target
$c-1$ for its prescribed label $c$. At most $4rp^2M/m<l$ candidates
are deficient for some target. Choose any other candidate and
restrict the affected future sets to its neighbors of the prescribed
labels. Each retains at least a $1/(2p)$ fraction of its size.

\begin{proof}[Proof of Proposition~\ref{prop:general}]
Bertrand's postulate gives $8k<p<16k$, so $2^{s+1}-1=2k-3<p$
and $M=p^8=O((2^h)^8)$. Since $M\ge30k^2$,
\[
 t=\left\lfloor\frac{M-1}{5k^2}\right\rfloor
 \ge\frac{M-5k^2}{5k^2}\ge\frac{M}{6k^2}.
\]

We refine the selection estimate in two ways.

\emph{Nonzero targets.} Fix a nonempty future set $B$. For $a\ne0$,
the sum below is independent of $a$, since multiplying $x$ by a
nonzero scalar permutes the whole space and scales the inner product.
Dropping the zero target in Lemma~\ref{lem:mix} gives
\[
 \sum_{x\in\FF_p^8}(pN_a(x)-|B|)^2
 \le \frac{(p^2-p)M|B|}{p-1}=pM|B|.
\]
Thus at most $4pM/|B|$ points are deficient in the whole space,
hence also in the current set. Only the outermost pair, labeled
$1$, requires target zero.

\emph{Previously restricted neighbors.} Choose the two outer endpoints
first, then the midpoints level by level, starting with the midpoint
of the whole interval. Each midpoint has exactly two earlier
neighbors, the endpoints of its interval. Each position has degree
at most $2s$, since at most two intervals of each length below the
root end there, and an outer endpoint has degree $s+1$.

After the first choice, every future neighbor $y$ of the current
position $x$ is the midpoint of an interval with endpoint $x$.
If its set has already been restricted, the other endpoint $z$ was
chosen earlier and accounts for its only prior restriction. The pair
$xz$ is itself prescribed and determines $y$ uniquely. Since $x$ has
at most two earlier neighbors, at most two future neighbors have
been restricted.

For the first choice, \eqref{eq:select} with $s+1$ neighbors gives
the sufficient condition $t^2>4(s+1)p^2M$. At each later choice
the current set has size at least $t/(4p^2)$. Each of the at most
two restricted future neighbors retains at least $t/(2p)$ candidates.
All other future neighbors retain at least $t$. Since all remaining
targets are nonzero, at most
\[
 4pM\left(\frac{2}{t/(2p)}+\frac{2s}{t}\right)
 =\frac{4pM}{t}(4p+2s)
\]
candidates are deficient for some constraint. Hence it suffices that
$t^2>16p^3M(4p+2s)$, which also implies the first inequality.
Using $t\ge M/(6k^2)$ and $M=p^8$, this follows from
\[
 p^4>4096k^4>576k^4(4+2s/p),
\]
since $p>8k$ and $s<k$. Thus we can meet every prescription.
\end{proof}

\section{Smaller examples at heights one and two}\label{sec:examples}

Set $F_1=F(1;7,12)$ and $F_2=F(2;17,11)$. The first uses all
seven labels. In the second, labels $16,17$ are unused by edges.
A direct count of the remaining neighbors improves on the uniform
bound $2s$ and permits these smaller fields.

\begin{proposition}[Selecting the tree]\label{prop:select}
Every order of $F_h$, $h=1,2$, contains an increasing $J_{h+1}$.
\end{proposition}
\begin{proof}
Use the selection step of Section~\ref{sec:field} in the orders
\[
 \begin{array}{c|l}
 h=1&2,0,4,1,3\\
 h=2&0,8,4,2,6,1,3,5,7 .
 \end{array}
\]
After each restriction divide the affected lower bounds by $2p$
and round down. Here is the complete arithmetic, starting at $t$ in each chunk.
A row with several positions applies to each separately. The last
column gives the integer part of $lm/(4p^2M)$.
\[
\begin{array}{crrrrc}
\toprule
 h&\text{position}&r& l&m&\lfloor lm/(4p^2M)\rfloor\\
\midrule
 1&2&4&110\,730\,297&110\,730\,297&4519\\
  &0&2&7\,909\,306&7\,909\,306&23\\
  &4&1&564\,950&7\,909\,306&1\\
\midrule
 2&0&4&84\,621\,966\,191&84\,621\,966\,191&180746\\
  &8&3&2\,488\,881\,358&2\,488\,881\,358&156\\
  &4&4&73\,202\,392&2\,488\,881\,358&4\\
  &2,6&2&73\,202\,392&2\,488\,881\,358&4\\
\bottomrule
\end{array}
\]
When the last column equals $r$ the inequality is still strict,
since $4p^2M$ does not divide either of the corresponding products.
The remaining positions are unconstrained by each other and have
at least $564\,950$ or $73\,202\,392$ choices, respectively.
Thus every prescribed pair has the required color. By~\eqref{eq:field}
all the edges of $J_{h+1}$ are present.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:D}]
Propositions~\ref{prop:general} and~\ref{prop:select} together with
Lemma~\ref{lem:ordtree} exclude $S_h$ in each case. The natural
$T_{h+1}$-coloring and Lemmas~\ref{lem:tree}, \ref{lem:rec}
and~\ref{lem:val} give the density $a_h$ and degree $2^h$.
The recursion gives $a_1=2\sqrt3/9$. Substituting $a_1=1-4/(27a_2^2)$ into
$27a_1^2=4$ yields $621a_2^4-216a_2^2+16=0$, and
Lemma~\ref{lem:val} gives degree four.
\end{proof}

\section{Verification and formalization}\label{sec:verify}

The order exclusions for $F_{17}$ and $F^-$, the prime witnesses in
Table~\ref{tab:primes} and the compatibility tests in
Appendix~\ref{sec:small} are finite calculations. All verification
scripts, witness tables and Lean~4 files are archived in the public
companion repository
\href{https://github.com/Tchotchke/math-companions/tree/main/single-3graph-degrees}{\texttt{github.com/Tchotchke/math-companions}}
under the directory \texttt{single-3graph-degrees}. We describe the
scope of each replay separately.

\paragraph{Exact calculations.}
The companion command \texttt{./verify.sh} uses only the Python
standard library, integers and rational arithmetic. No solver is
called. The file \texttt{verify\_0A.py} checks Table~\ref{tab:graph},
all four colorings, the comparison clauses and their exhaustive
refutation. As a control, removing the three exceptional edges
restores $P_2$-colorability. It also tests the four mixed products
at $r=2$, the two pair conventions, the quadratic evaluations and
initial steps of the radical recursion. The mixed products are
unnecessary for Theorem~\ref{thm:B}.

The file \texttt{verify\_81.py} reads $F_{17}$ from
\texttt{verify\_0A.py}, deletes the $26$ triples of
Corollary~\ref{cor:minimal} and compares the result with
\texttt{F17-81-edges.txt}. It checks the restricted upper colorings,
runs the same exhaustive order search on $F^-$ and reconstructs a
$P_2$-coloring for each single-edge deletion from the orders in
\texttt{deletions81.txt}. It bounds the square root in the maximizing
point between consecutive multiples of $10^{-20}$ and uses rational
interval arithmetic to enclose the cubic maximum in
Corollary~\ref{cor:minimal} and compare it with $\pi_u(F_{17})$.
The lifting argument is proved on paper. These checks are separate
from the Lean proof for $F_{17}$.

The file \texttt{verify\_1A.py} implements the partial-table
recursion, checks the $310$ relative crossing orders independently
of Lemma~\ref{lem:cross}, and verifies the selection inequalities
and sample embedded trees for $F_1,F_2$ using~\eqref{eq:field}.
For heights $1$ through $13$ it checks the dimension-eight parameters,
both selection inequalities and the midpoint order in
Proposition~\ref{prop:general}, including the bound of two previously
restricted future neighbors, each restricted once. It also checks the
cubic identities and exceptions, small instances of the rank tests,
and all modular witnesses in Table~\ref{tab:primes}.
No field graph needs to be stored.

\paragraph{Kernel replay.}
With Lean and Mathlib 4.37.1, \texttt{./verify\_lean.sh} builds
and replays $22$ modules in fresh directories. It checks warnings
as errors, runs \texttt{leanchecker}, and inspects the axiom
dependencies of $30$ named declarations. The only allowed axioms
are \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. There are no uses of \texttt{sorry} or
\texttt{native\_decide}.

In \texttt{lean\_single17}, \texttt{Model} defines colorability and
proves the two necessary pattern exclusions. The script
\texttt{emit.py} generates \texttt{Witness} from the edge and color
data and \texttt{NoOrder} from the comparison clauses and the text
trace \texttt{order.lrat}. The trace supplies hints for ordinary Lean
proofs. It is independent of the Python case split and need not be
trusted. \texttt{Colors} verifies the upper colorings, \texttt{Density}
computes the supremum over unweighted palettes, including the limit
by cloning, and \texttt{Transfer} deduces Theorem~\ref{thm:B} from
the specialized equality~\eqref{eq:lam}.

The sixteen modules in \texttt{lean\_degrees} cover three parts of the proof.
\begin{itemize}
\item \texttt{Model}, \texttt{Mixing}, \texttt{Chunks}, \texttt{Select},
\texttt{Embed} and \texttt{Trees} formalize $F_1,F_2$,
their natural colorings, the variance and separation lemmas, and
the two exclusions. \texttt{Density}, \texttt{Quartic} and
\texttt{Transfer} give the palette suprema, the quartic degree and
the two density statements under~\eqref{eq:lam}.
\item \texttt{Cubic}, \texttt{CubicPalette}, \texttt{Clones} and
\texttt{Realize} prove the four-color optimum, the tree tests and
mixed-product exclusions, the equality of suprema and the existence
of a single graph with the stated cubic minimal polynomial, made
monic. The last implication takes Lamaison's theorem and the
sufficiency direction of KKLT~\cite[Theorem~16]{KKLT} for the four tests as
explicit hypotheses.
\item \texttt{BlockDual} proves the general nested rank criterion.
\texttt{BlockOpt} proves the fixed-mass minimization for the loss
expression. \texttt{Parameters} classifies rational roots of the
critical cubic and proves irreducibility outside $8,63$.
\end{itemize}

The mathematical inputs to Theorems~\ref{thm:B} and~\ref{thm:D}
from the palette literature consist solely of Lamaison's theorem.
Theorems~\ref{thm:A} and~\ref{thm:C} and Corollary~\ref{cor:family}
also use KKLT~\cite[Theorem~16]{KKLT}. The general specialization in
Theorem~\ref{thm:A} uses Castillo--Dietmann. These inputs are
external. The general realization and field recovery arguments, the
passage from the critical degrees to the full parameter classification,
and the arbitrary-height construction and valuation proof are
arguments on paper. The two size exclusions are exact Python
computations with the reductions proved in Appendix~\ref{sec:small}.

\newpage
\section{Open problems}\label{sec:open}

\paragraph{The fewest vertices.}
What is the least order of a $3$-graph with irrational uniform
Tur\'an density? Theorem~\ref{thm:B} gives an upper bound of $17$.
Proposition~\ref{prop:size} does not give a general lower bound.
Even for the first tree palette it remains to decide whether $14$
vertices suffice.

\paragraph{Short edge lists.}
Among all $3$-graphs with density $\pi_u(F_{17})$, what is the
minimum number of vertices? What is the minimum number of edges?
Corollary~\ref{cor:minimal} gives upper bounds of $17$ and $81$,
respectively.

Can one give a graph for the positive cubic root in
Theorem~\ref{thm:C} by an edge list comparable in size to
Table~\ref{tab:graph}? For the quartic $a_2$ the edge rule is
short, but its vertex set has $34\,271\,896\,307\,633$ elements.
Can a small graph realize the same value?

\paragraph{A fixed low part.}
Is $G(z,1)$ irreducible for every choice in~\eqref{eq:sizes}?
A positive answer would remove the specialization step for realizing
one value of each degree. Table~\ref{tab:primes} settles only
$d\le30$.

\paragraph{Ordinary and uniform density.}
What is the ordinary Tur\'an density of $F_{17}$? More generally,
can one exhibit a single $3$-graph whose ordinary and uniform
densities are both irrational and determine both values? The pair
colorings here control the uniform problem. For the ordinary problem
one must also account for hosts with large sparse vertex sets.

\clearpage
\appendix
\makeatletter
\let\savedseccntformat\@seccntformat
\renewcommand{\@seccntformat}[1]{Appendix~\thesection:\quad}
\section{Size lower bounds for the tree palettes}\label{sec:small}
\let\@seccntformat\savedseccntformat
\makeatother

These bounds apply only to the indicated palette conditions.
The minimum orders for the two densities remain open.

\begin{proposition}\label{prop:size}
If $F$ is $T_2$-colorable and has no $S_1$-coloring, then
$|V(F)|\ge14$. If $F$ is $T_3$-colorable and has no $S_2$-coloring,
then $|V(F)|\ge33$.
\end{proposition}

\subsection{A finite compatibility test}

Label the vertices $0,\ldots,n-1$ in an order witnessing $T_s$,
called the natural order. For each trial order, list all partial
pair colorings of increasing copies of $J_s$. On each subsequence
of $2^s+1$ vertices, read each edge in \emph{natural} order and try
all words $(2b,b,2b+1)$, $1\le b<2^s$, requiring shared pairs to agree.
Equivalently, work up from the leaves, grouping tables by endpoint
color. Try every feasible midpoint and root word, joining child
tables with the prescribed endpoint colors. The children share no
pair, so induction gives all tables.

If all trial orders contain $J_s$, their lists admit a compatible
choice of one table each. Conversely, such a choice colors the
union of the copies, with unused pairs filled arbitrarily.
\begin{quote}
\begin{minipage}{\linewidth}\small
\begin{tabbing}
\quad\=\quad\=\quad\=\kill
\textsc{Compatible}$(\mathcal L)$\\
\>If $\mathcal L$ has no lists return true. If a list is empty return false.\\
\>Choose a shortest list $L$.\\
\>For each table $R$ in $L$ in turn,\\
\>\>form $\mathcal L'$ by dropping all lists containing $R$ and deleting\\
\>\>from the other lists every table disagreeing with $R$ on any pair.\\
\>\>If \textsc{Compatible}$(\mathcal L')$ returns true, return true.\\
\>\>Delete $R$ from every list of $\mathcal L$.\\
\>Return false.
\end{tabbing}
\end{minipage}
\end{quote}
Every selection uses some $R\in L$. A failed branch excludes all
selections using $R$, justifying its deletion by induction on the
number of lists.

\paragraph{The two finite inputs.}
For $s=2,n=13$ each three-digit hexadecimal string $ijk$ below
specifies a left rotation of the natural sequence by $i$ places,
then swaps of positions $j-1,j$ and $k-1,k$ in succession.
Positions start at zero and a zero swap digit skips that operation.
\begin{center}\small\ttfamily
\begin{tabular}{@{}l@{}}
656 787 534 8A9 543 89A 989 A60 478 370 A54 7AB 576\\
880 7BA A67 A78 7A5 623 365 775 8A6 7A2 487 867 683\\
770 573 A45 660 7A0 570 620 7B0 630 780 6CC 650 7CC
\end{tabular}
\end{center}
For $s=3,n=16$ each hexadecimal mask specifies disjoint adjacent
swaps. Bit $i$, with bit zero least significant, swaps positions
$i,i+1$.
\begin{center}\small\ttfamily
\begin{tabular}{@{}l@{}}
5555 52A5 5551 4555 52A9 4AA5 5545 5155 52A1 42A5 4AA9 4551\\
4AA1 42A9 5549 4955 5541 4155 54A5 5295 5151 4545 54A9 5525\\
4A95 5255 5145 4951 4549 54A1 4295 5529 4A55 5291 44A5
\end{tabular}
\end{center}
For the first input the $39$ lists give false in $13\,038$ recursive
calls. For the second the $35$ lists contain $17\,708$ distinct
tables and give false in $141\,437$ calls. The counts use the
iteration order of \texttt{verify\_1A.py}. Only the two negative
answers are needed.

\subsection{Doubling the second exclusion}

\begin{lemma}[No crossing tree]\label{lem:cross}
Split a naturally $T_3$-colored graph into two consecutive parts.
Place the second part first, retaining natural order within each part
up to disjoint adjacent swaps. An increasing $J_3$ in this trial
order must lie wholly in one part.
\end{lemma}
\begin{proof}
Restriction of disjoint adjacent swaps to a subsequence produces
disjoint adjacent swaps on that subsequence. Consider first a
five-vertex child $x_0,\ldots,x_4$ lying within one part, indexed
in trial order. Its root vertices $x_0,x_2,x_4$ are in natural
order because the gaps are at least two. Let $r$ be the color of
$x_0x_4$. If $r\ge4$, the colors $2r,2r+1$ of $x_0x_2,x_2x_4$
exceed seven. In their leaf triangles they cannot be middle colors.
By parity the first must be the left pair, forcing $x_1$ past
$x_2$ in natural order. The second must be the right pair, forcing
$x_3$ before $x_2$. This swaps $x_2$ with both neighbors, which is
impossible. Thus $r\le3$.

In a crossing nine-tuple exactly one five-vertex child lies in one
part. In the natural order of the three root vertices, the two
in that part are consecutive. Their pair has color $2b$ or $2b+1$
in the root word. Since this is at most three, $b=1$. The endpoint
shared by the children is extreme among the root vertices in
natural order, because the parts have exchanged places. Thus the
crossing child's endpoint pair is the long pair of the root and
has color $1$. In the crossing child's own root triangle, its
midpoint lies outside its endpoints in natural order. Indeed, it
shares a part with one endpoint, stays in relative order with that
endpoint by the gap of two, and switches sides relative to the other.
So the pair colored $1$ would be a short pair, impossible in $T_3$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:size}]
The first test gives an order without $J_2$ on $13$ vertices.
On $32$ vertices use the second test in each half of $16$ to avoid
internal copies of $J_3$, then exchange halves to exclude crossing
copies by Lemma~\ref{lem:cross}. Apply Lemma~\ref{lem:ordtree} in
both cases, padding smaller graphs by isolated vertices.
\end{proof}


\begin{thebibliography}{99}
\small\raggedright
\setlength{\itemsep}{0pt}
\setlength{\parsep}{0pt}

\bibitem{CD}
A. Castillo and R. Dietmann,
On Hilbert's irreducibility theorem,
\emph{Acta Arith.} \textbf{180} (2017), 1--14, \arx{1602.00314}.

\bibitem{JLO}
S. Jiang, A. Lamaison and M. Ouyang,
Property O and Erd\H{o}s--Szekeres properties in linear hypergraphs,
\arx{2509.08692}.

\bibitem{KPSS}
D. King, S. Piga, M. Sales and B. Sch\"ulke,
On possible uniform Tur\'an densities,
\arx{2504.21220v2}.

\bibitem{KSS}
D. King, M. Sales and B. Sch\"ulke,
Lagrangians are attained as uniform Tur\'an densities,
\arx{2412.07297}.

\bibitem{KKLT}
D. Kr\'al', F. Ku\v{c}er\'ak, A. Lamaison and G. Tardos,
Uniform Tur\'an density---palette classification,
\arx{2505.17325v3}.

\bibitem{Lam}
A. Lamaison,
Palettes determine uniform Tur\'an density,
\arx{2408.09643}.

\bibitem{LL}
H. Li and X. Liu,
On possible Tur\'an densities under general uniformity conditions,
\arx{2610.07049v3}.

\bibitem{LSWZ}
H. Lin, G. Sun, G. Wang and W. Zhou,
Uniform Tur\'an densities of $k$-uniform hypergraphs,
\arx{2605.15105}.

\bibitem{LWZZ}
H. Lin, G. Wang, W. Zhou and Y. Zhou,
Extremal problems in uniformly dense hypergraphs and digraphs,
\arx{2603.10766}.

\bibitem{LP}
X. Liu and O. Pikhurko,
Hypergraph Tur\'an densities can have arbitrarily large algebraic degree,
\href{https://doi.org/10.1016/j.jctb.2023.03.003}{\emph{J. Combin. Theory Ser. B}} \textbf{161} (2023), 407--416.

\bibitem{Reiher}
C. Reiher,
Extremal problems in uniformly dense hypergraphs,
\href{https://arxiv.org/abs/1901.04027}{\emph{European J. Combin.}} \textbf{88} (2020), 103117.

\bibitem{XY}
Y. Xiao and H. Yang,
Prescribed number fields in single degree Tur\'an spectra,
\arx{2611.41011}.

\end{thebibliography}
\end{document}